\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={The Regular Cyclic Point on the Boundary: Weighted Positivity and Participation Maxima on Collision Cells},
  pdfauthor={Adam Guetz},
  pdfsubject={Residual-symmetry critical points and Pluecker-participation maxima on collision positroid cells},
  pdfkeywords={positive Grassmannian, Pluecker coordinates, participation ratio, positroid cells, residual symmetry}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Part}{Part}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\supp}{supp}
\newcommand{\Ccyc}{C_{\mathrm{cyc}}}
\newcommand{\R}{\mathbb{R}}

\title{The Regular Cyclic Point on the Boundary:\\
Weighted Positivity and Participation Maxima on Collision Cells}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present proof candidates, pending external mathematical review, for
Plücker-participation maximization on collision cells of the totally
nonnegative Grassmannian. Participation is invariant under the residual
dihedral stabilizer of a cell. On its open smooth stratum, a critical point
of the restriction to the fixed locus is critical on the whole cell.
For clean cells, the uniform Plücker point attains the Cauchy--Schwarz bound.
For every nonempty consecutive-block collision cell, a weight-averaging
reduction and weighted comass argument give a candidate proof of existence
and uniqueness in the open cell. The spectral ingredients are simplicity of
the weighted sign matrix and its distinguished hyperplane compression, and
strict positivity of the calibrated Plücker vectors via even and contracted
odd compounds. Uniqueness and invariance then imply fixedness under the full
stabilizer. The maximizing value is explicit in every rank: with
$\theta_d(x)=\sum_a\arctan(d_a/x)$ over the block sizes $d$, it is a product
of squared level points of $\theta_d$, multiplied by the number $n$ of columns
when the rank is odd. In ranks two and three it is the
largest root of an explicit polynomial in the elementary symmetric functions
of the block sizes. In every rank it depends only on the multiset of block
sizes. Numerical searches on nine cells are corroboration only. We make no general
optimization claim for other positroid cells, no operator identification
with statistical-mechanical models, and no intrinsic concyclicity claim.
\end{abstract}

\section{Introduction}\label{sec:intro}

The totally nonnegative Grassmannian has a unique fixed point of the signed
cyclic shift, the regular cyclic point \cite{Karp2018}. The companion
preprint gives proof candidates for its sharp participation maximum and
uniqueness on the top cell \cite{flagship}; a second companion gives a
quantitative form of that uniqueness, with a sharp constant \cite{stability},
which is not used here. Regular top-cell critical
measurements give the same point in the setting of \cite{Galashin} (Proposition~7.4 there).

Here we study open boundary positroid cells and their residual dihedral
stabilizers. Symmetry alone implies criticality at a critical point of the
fixed-locus restriction; it does not imply global optimality. For collision
cells we supply a separate comass optimization argument. Its uniqueness
conclusion, combined with invariance, implies that the optimizer is fixed by
the full stabilizer. This is the scope of the boundary analogue considered
here. The maximizing value is explicit in every rank (Theorem~\ref{thm:value}) but does not
identify the cell, since it depends only on the multiset of block sizes.

All new results below are proof candidates pending external mathematical
review; the numerical census is evidence only.

\subsection*{Main results}

The conceptual boundary statement is the following symmetric-criticality theorem.

\begin{theorem}[symmetric criticality on a boundary cell]\label{thm:main}
Let $S\subseteq\partial\Gr_{\ge0}(k,n)$ be an open positroid cell with residual symmetry
$G=\Stab_{D_n}(S)$, and suppose $S^G\neq\emptyset$. Then $S^G$ is a closed embedded submanifold of $S$
(possibly with components of different dimensions), and every critical point of
$\Part|_{S^G}$ is a critical point of $\Part$ on $S$. In particular, if $\Part|_{S^G}$ attains its
supremum at $p\in S^G$, then $p$ is a critical point of $\Part$ on $S$.
\end{theorem}

The new spectral input is positivity, not merely simplicity, of the calibrated planes.

\begin{theorem}[weighted positivity in every rank]\label{thm:weighted-positivity}
Let $N\ge3$, let $S=\operatorname{diag}(s_0,\dots,s_{N-1})$ be any positive diagonal, and let
$\widehat A_{ij}=\operatorname{sgn}(j-i)$.
\begin{enumerate}
\item For every even $2m\le N$, the real span of the top $m$ singular pairs of $S\widehat AS$ is a point
of $\Gr_{>0}(2m,N)$, up to global orientation.
\item Put $g=S\mathbf 1$ and compress $S\widehat AS$ to $g^\perp$. For every odd $2m+1\le N$, $m\ge1$,
the real span of $g$ and the top $m$ singular pairs of that compression is a point of
$\Gr_{>0}(2m+1,N)$, up to global orientation.
\end{enumerate}
Both conclusions hold for every positive $S$, not only for collision weights.
\end{theorem}

This gives the paper's global-maximization theorem on the collision families.

\begin{theorem}[every collision cell]\label{thm:collision}
Let $S$ be a collision cell of $\Gr_{\ge0}(k,n)$ obtained by making any family of disjoint consecutive
blocks of nonzero columns proportional, with no additional vanishing maximal minors.
Include singleton blocks and let $q$ be the number of blocks; assume $q\ge k$.
For a block crossing the cyclic seam, use the positivity-preserving signed cyclic shift
to place the cut between blocks. The regular cyclic point of $S$ is the unique global maximizer of $\Part$
on $S$, for every $1<k<n$.
\end{theorem}

The maximizing value is explicit in every rank. Write $[k\ \mathrm{odd}]$ for $1$ when $k$ is odd and $0$ when
$k$ is even.

\begin{theorem}[the maximizing value in every rank]\label{thm:value}
Let $S$ be a collision cell as in Theorem~\ref{thm:collision}, with block sizes $d=(d_1,\dots,d_q)$ in cyclic
order, $\sum_a d_a=n$ and $q\ge k$. For $x>0$ put $\theta_d(x)=\sum_{a=1}^{q}\arctan(d_a/x)$. It decreases
strictly from $q\pi/2$ to $0$, so for each $1\le\alpha\le q-1$ there is a unique $x_\alpha>0$ with
$\theta_d(x_\alpha)=\alpha\pi/2$. Then
\[
  \max_S\Part\;=\;n^{[k\ \mathrm{odd}]}\prod_{a=1}^{\lfloor k/2\rfloor}x_{2a-1+[k\ \mathrm{odd}]}^{2}.
\]
In particular the maximizing value depends only on the multiset of block sizes, in every rank.
\end{theorem}

For all-singleton blocks, $\theta_d(x)=n\arctan(1/x)$ and $x_\alpha=\cot(\alpha\pi/2n)$, which recovers the top-cell
value of \cite{flagship}.
More generally, for $q$ equal blocks of size $c$, $\theta_d(x)=q\arctan(c/x)$ and $x_\alpha=c\cot(\alpha\pi/2q)$, so
$\max_S\Part=c^kF_{k,q}$, where $F_{k,q}$ is the top-cell maximum of \cite{flagship} on $\Gr_{>0}(k,q)$ and $F_{k,k}=1$. For $k=2$ the theorem is Proposition~\ref{prop:k2value}, and for $k=q$ it is the clean
value $\prod_a d_a$.

The proof candidate for Theorem~\ref{thm:main} appears in \S\ref{sec:main}.  The collision theorem is assembled in
\S\ref{sec:open}: the weight-split reduction forces each collided block to equal weight and turns
participation into the comass of a calibrated form on a block-diagonal subspace.  Lemma~\ref{lem:simple}
proves that both $S\widehat AS$ and its compression to $(S\mathbf1)^\perp$ have simple spectrum for every
positive diagonal $S$. The rank-three part of Theorem~\ref{thm:weighted-positivity} follows from a
zero-winding argument that identifies the rescaled eigenmode with the vertices of a strictly convex polygon
(Proposition~\ref{prop:positivity-k3}). The even-rank part follows because every even compound of the sign
matrix is nonnegative and irreducible, so its Perron vector is the Pl\"ucker vector of the top calibrated pairs
(Proposition~\ref{prop:positivity-even}). The general odd-rank part follows by a contracted-compound
construction that turns every matrix entry into an augmented even sign-matrix minor
(Proposition~\ref{prop:positivity-odd}); Propositions~\ref{prop:positivity-k2}
and~\ref{prop:positivity-k3} retain independent geometric proofs in the first two nontrivial ranks. Clean cells
are settled independently by Cauchy--Schwarz (Proposition~\ref{prop:clean}), and Table~\ref{tab:univ}
records nine numerical candidates on collision cells.

At equal weights the spectral recurrence recovers Fourier modes. Its
weighted version has nonconstant amplitudes; Remark~\ref{rem:discrete}
states the precise propagation law and separates it from possible analogies
with discrete holomorphic constructions.

Theorem~\ref{thm:main} is vacuous for cells with trivial residual symmetry, and \S\ref{sec:notclaimed} lists
what is not claimed. Theorem~\ref{thm:value} is proved in \S\ref{sec:value}; for $k=2$ and $k=3$ the value is
the largest root of an explicit polynomial in the block sizes (Proposition~\ref{prop:k2value} and
Corollary~\ref{cor:k3value}). Since the value does not identify the cell, what the paper says about the point
itself is the \emph{symmetry} characterization, not a description of its shape.

The appendix records, statement by statement, what is formalized in Lean~4 (the \texttt{cyclic\_point/}
directory of \texttt{positive-geometry-lean}, version 0.2.0). Of the 23 statements it lists, nine are proved there
under their stated hypotheses, eight in part or in a different form, and six are not formalized,
Theorem~\ref{thm:main} among them.

\section{Setup}\label{sec:setup}

Let $\Gr_{\ge0}(k,n)$ be the totally nonnegative Grassmannian, with Plücker coordinates
$\Delta_I\ge0$ indexed by $k$-subsets $I\subseteq[n]$. The \emph{participation}
\begin{equation}\label{eq:part}
  \Part(C)\;=\;\frac{\bigl(\sum_{|I|=k}\Delta_I(C)\bigr)^2}{\sum_{|I|=k}\Delta_I(C)^2}
\end{equation}
is a scale-invariant ratio in $[1,\binom{n}{k}]$ measuring how many Plücker coordinates participate
meaningfully; it is maximized over the top cell $\Gr_{>0}(k,n)$ exactly at the regular cyclic point
$\Ccyc$, whose Plücker coordinates are the regular chord products
$\Delta_I(\Ccyc)\propto\prod_{a<b\in I}\lvert\zeta^{b}-\zeta^{a}\rvert$, $\zeta=e^{2\pi i/n}$
\cite{flagship,Karp2018}. We use participation in the fixed standard ambient coordinates; it is
unchanged by row basis changes but not by ambient column reweighting.

We work on the open \emph{positroid cells} $S\subseteq\partial\Gr_{\ge0}(k,n)$: the strata on which a
prescribed set of Plücker coordinates vanishes and the complementary (surviving) set is strictly positive.
Each open cell is a smooth manifold --- Postnikov's parametrization identifies it with $\R_{>0}^{d}$
\cite[Theorem~6.5]{Postnikov2006} --- while its closure $\overline S$ is compact and is not assumed to be a smooth manifold;
all criticality statements below are made on the open stratum. The cyclic group $\mathbb{Z}/n$ acts on $\Gr_{\ge0}(k,n)$ by
the sign-twisted shift that preserves total nonnegativity \cite[\S1]{Karp2018}; together with the
reflection $w_0:i\mapsto n+1-i$ this gives a dihedral action $D_n$. That the reflection is available is
elementary: reversing the column order of a $k\times n$ matrix carries $\Delta_{w_0(I)}$ to $\Delta_I$ up
to the single global sign $(-1)^{\binom{k}{2}}$, which is independent of $I$, so after one fixed rescaling
it preserves $\Gr_{\ge0}(k,n)$ and permutes the values $\{\Delta_I\}$ exactly. Each
$D_n$-element permutes the Plücker coordinates (up to
the positivity-preserving twist), so by \eqref{eq:part}:

\begin{lemma}\label{lem:Ginv}
$\Part$ is invariant under the $D_n$-action: $\Part(g\cdot C)=\Part(C)$ for all $g\in D_n$.
\end{lemma}

\begin{proof}
$g$ permutes the values $\{\Delta_I\}$ exactly --- the sign-twist convention of \cite{Karp2018} is what
makes the induced permutation of Plücker values sign-free on $\Gr_{\ge0}$ --- and both $\sum_I\Delta_I$ and
$\sum_I\Delta_I^2$ are
symmetric functions of the coordinates, hence invariant under any permutation of them.
\end{proof}

For a cell $S$ write $G=\Stab_{D_n}(S)=\{g\in D_n: g\cdot S=S\}$ for its \emph{residual symmetry}, and
$S^G=\{C\in S: g\cdot C=C\ \forall g\in G\}$ for the $G$-fixed locus. By Lemma~\ref{lem:Ginv}, $\Part$ is
$G$-invariant on the $G$-invariant manifold $S$. For a subgroup generated by a power of the cyclic shift these fixed loci have been studied in their own right by Fraser, whose cell theorem \cite[Theorem~5.1]{Fraser2020} gives that the fixed part of every invariant positroid cell is a nonempty cell, so that $S^G\neq\emptyset$ when $G$ consists of rotations; no statement below depends on that description, and a stabilizer containing a reflection is not covered by it.

\section{The boundary regular cyclic point}\label{sec:main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
$G$ is finite and acts smoothly on the smooth manifold $S$, and by Lemma~\ref{lem:Ginv} $\Part$ is
$G$-invariant. Choose a $G$-invariant Riemannian metric on $S$ (average any metric over $G$); the fixed
locus of a finite group of isometries is a closed, totally geodesic embedded submanifold (exponential chart
at a fixed point). By Palais's principle of symmetric criticality
\cite[\S2 (The Riemannian Case)]{Palais1979}, for a $G$-invariant $C^1$ function on a Riemannian
$G$-manifold, a critical point $p\in S^G$ of $\Part|_{S^G}$ is a critical point of $\Part$ on $S$; the
converse is immediate. Finally, a point of the manifold $S^G$ at which
$\Part|_{S^G}$ attains its supremum is a critical point of $\Part|_{S^G}$, hence of $\Part$ on $S$.
\end{proof}

\begin{definition}\label{def:bcyc}
A \emph{regular cyclic point of the cell $S$} is a global maximizer of $\Part$ over $S^G$, whenever
$S^G\neq\emptyset$ and the maximum is attained; by Theorem~\ref{thm:main} it is then a critical point of
$\Part$ on $S$. Uniqueness is asserted here for the clean and collision families and for the finite $\Gr_{\ge0}(3,6)$ case in Remark~\ref{rem:attainment}.
Attainment holds, in the open stratum, for every cell family treated in this note
(Remark~\ref{rem:attainment}).
\end{definition}

\begin{remark}[attainment]\label{rem:attainment}
Existence of the maximizer is established separately, per family, and always in the open stratum: for a
clean cell the uniform point $u_S\in S$ attains the global bound $\Part\le m$ outright
(Proposition~\ref{prop:clean}); for every collision cell the weight-split reduction bounds $\Part$ on $S$
by a restricted comass, and the unique calibrated plane attaining that comass is realized by a point of $S$
with all surviving Plücker coordinates strictly positive in every rank
(Propositions~\ref{prop:positivity-even} and~\ref{prop:positivity-odd};
Theorems~\ref{thm:unique} and~\ref{thm:collision}). For a general cell no attainment claim is made: the supremum of $\Part$ over
the noncompact $S$ could a priori be approached only along a degeneration into $\overline S\setminus S$,
and a maximum over the compact closure $\overline S$ may land in a deeper stratum --- a critical point of
that stratum's own restricted problem (with its own, possibly larger, stabilizer), not of $S$. We do not
formulate the stratified closure statement here.
In one finite case we report an exact computation. The certificates and verifier are not included in this deposit. The reported result is as follows: for each of the $161$ positroid cells $S$ of
$\Gr_{\ge0}(3,6)$ in which every index lies in some basis and no index lies in every basis, a positive
semidefinite certificate built from the quadratic Plücker relations shows that the maximum of $\Part$ over
$\overline S$ is attained at exactly one point, and that this point lies in $S$.
\end{remark}

Theorem~\ref{thm:main} is the boundary analogue of the top-cell mechanism of \cite{flagship}: the residual
symmetry pins a participation critical point, just as the full cyclic symmetry pins $\Ccyc$. What it does
\emph{not} assert is that this critical point is the \emph{global} participation maximizer on $S$; that is
the content of the next sections: an exact argument for clean cells (\S\ref{sec:clean}),
numerical candidates on nine collision cells (\S\ref{sec:univ}), and a proof candidate
for all collision cells (\S\ref{sec:open}, Theorem~\ref{thm:collision}).

\section{The clean cells: an exact maximizer}\label{sec:clean}

Call a cell $S$ \emph{clean} if the uniform point $u_S$ --- all surviving Plücker coordinates equal --- lies
on $S$ (i.e.\ $u_S$ satisfies all Plücker relations, and its support is exactly $\supp(S)$, which places it
in the open cell since positroid cells partition $\Gr_{\ge0}$ by vanishing pattern).

\begin{proposition}\label{prop:clean}
If $S$ is clean with $m=\lvert\supp(S)\rvert$ surviving coordinates, then $u_S$ is the global maximizer of
$\Part$ on $S$, it is $G$-fixed, and $\Part(u_S)=m$.
\end{proposition}

\begin{proof}
By Cauchy--Schwarz, $\bigl(\sum_{I\in\supp(S)}\Delta_I\bigr)^2\le m\sum_{I\in\supp(S)}\Delta_I^2$ with
equality iff all $\Delta_I$ are equal; so $\Part\le m$ on $S$ with equality only at $u_S$, which lies on $S$
by cleanness. The uniform point is fixed by every coordinate permutation preserving $S$, hence by $G$.
\end{proof}

\noindent\emph{Examples.} On $\Gr_{\ge0}(2,4)$ the codimension-one cell $\Delta_{12}=0$ is clean: the lone
relation $\Delta_{12}\Delta_{34}-\Delta_{13}\Delta_{24}+\Delta_{14}\Delta_{23}=0$ reduces to
$\Delta_{13}\Delta_{24}=\Delta_{14}\Delta_{23}$, satisfied by $u_S$; here $m=5$ and $\Part=5$. On
$\Gr_{\ge0}(3,6)$ the triple-collision cell $t_1=t_2=t_3$ (columns $1,2,3$ mutually proportional, so
$\Delta_I=0$ whenever $\lvert I\cap\{1,2,3\}\rvert\ge2$) is clean with $m=10$ and $\Part=10$.
For an explicit representative, take columns $e_1,e_1,e_1,e_2,e_3,(1,-1,1)^{\mathsf T}$;
all ten surviving ordered maximal minors equal one. In each clean
case the regular cyclic point of $S$ is the uniform point and Theorem~\ref{thm:main} is sharp and exact.

\section{Numerical candidates}\label{sec:univ}

The numerical searches below provide corroboration for the collision
families. They do not establish globality or uniqueness independently of
Theorems~\ref{thm:unique} and~\ref{thm:collision}. We used the moment coordinates
$\mu_i(C)=\sum_{I\ni i}\Delta_I^2/\sum_I\Delta_I^2$, with $\sum_i\mu_i=k$,
as a necessary symmetry diagnostic: a $G$-fixed point has
$\mu_i=\mu_{g(i)}$, but the converse is false. Searches from multiple starts
reported the listed candidate participation values and moment defects.
The search charts, iterates, stopping criteria, and precise scalar defect convention
are not supplied here; the entries are reported diagnostics. Agreement among
searches is numerical evidence only. Fixedness
requires comparing normalized Plücker coordinates, or the orthogonal
projector, under every generator of $G$.

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llrrl}
\hline
cell & residual reflection $\sigma$ & candidate $\Part$ & moment-defect & value, Thm.~\ref{thm:value} \\
\hline
$\Gr(2,4)$, $\Delta_{12}=0$ & $(12)(34)$ & $5$ (exact) & $1.5\times10^{-8}$ & $5$ \\
$\Gr(2,5)$, $\Delta_{12}=0$ & $(12)(35)$ & $8.77200$ & $6.7\times10^{-9}$ & $(9+\sqrt{73})/2$ \\
$\Gr(2,6)$, $\Delta_{12}=0$ & $(12)(36)(45)$ & $13.32456$ & $1.5\times10^{-8}$ & $7+2\sqrt{10}$ \\
$\Gr(2,6)$, $\Delta_{12}=\Delta_{56}=0$ & $w_0$ & $12.68466$ & $2.9\times10^{-8}$ & $(13+3\sqrt{17})/2$ \\
$\Gr(2,6)$, triple collision $\{1,2,3\}$ & $(13)(46)$ & $11.74456$ & $7.3\times10^{-9}$ & $6+\sqrt{33}$ \\
$\Gr(3,6)$, cols $1,2$ proportional & $(12)(36)(45)$ & $15.21110$ & $2.5\times10^{-8}$ & $8+2\sqrt{13}$ \\
$\Gr(3,6)$, triple collision $\{1,2,3\}$ & $(13)(46)$ & $10$ (exact, clean) & $5.2\times10^{-9}$ & $10$ \\
$\Gr(3,7)$, $\{1,2\},\{6,7\}$ proportional & $w_0$ & $23.82475$ & $8.7\times10^{-9}$ & $(25+3\sqrt{57})/2$ \\
$\Gr(4,8)$, cols $1,2$ proportional & $(12)(38)(47)(56)$ & $47.71860$ & $1.5\times10^{-8}$ & $47.71860$, see text \\
\hline
\end{tabular}
\caption{Numerical candidate maxima on nine collision cells, with the exact
values given by Theorem~\ref{thm:value}. The reported moment defect is below $10^{-7}$;
it is a necessary symmetry diagnostic, not a fixedness certificate. The
searches do not prove globality or uniqueness.}
\label{tab:univ}
\end{table}

The searched candidates agree with Theorem~\ref{thm:value} on all nine cells. The last cell has block sizes
$(2,1,1,1,1,1,1)$. For these sizes the
characteristic-polynomial calculation of Proposition~\ref{prop:k2value} gives squared pair-values
$t_1>t_2>t_3>0$ as the roots of $t^3-27t^2+55t-13$. Theorem~\ref{thm:value} gives $\Part(\max)=t_1t_2$, the
largest root of $y^3-55y^2+351y-169$, which lies between $47.71859$ and $47.71860$. The best searched
candidate is $47.718595$.

At a fixed point, moment coordinates are constant on stabilizer orbits.
Their weighted mean is $k/n$; distinct orbit values need not be equidistant
from this mean. No converse fixedness criterion is asserted.

\section{What is not claimed}\label{sec:notclaimed}

\paragraph{Rank-two values and asymptotics.} For $k=2$ the value is explicit
(Proposition~\ref{prop:k2value}). For $\Gr(2,n)$ with one collided pair, $n=5,\dots,8$, the values
$8.77200,13.32456,18.66644,24.80372$ are $(9+\sqrt{73})/2$, $7+2\sqrt{10}$ and the largest roots of
$t^3-20t^2+25t-2$ and $t^3-27t^2+55t-13$. These exact algebraic descriptions replace a trigonometric fit. We make no
exclusion claim about all rational-angle trigonometric representations.
For one collided pair, Proposition~\ref{prop:k2value} gives
$\arctan(2/\sigma)+(n-2)\arctan(1/\sigma)=\pi/2$.
Since $\arctan x\le x$ and $\arctan x\ge x/(1+x^2)$ for $x\ge0$,
this equation gives $\sigma\le 2n/\pi$ and, once $\sigma\to\infty$,
$\sigma\sim2n/\pi$. The divergence follows already from the $(n-2)$
equal terms. Hence $\Part(\max)/n^2\to(2/\pi)^2$.
The value does not identify the cell: by Theorem~\ref{thm:value}, in every rank, equal multisets of block
sizes give the same value.

\paragraph{No intrinsic concyclicity claim.}
Concyclicity of the column vectors in a rank-two representative depends on
its row basis. We make no assertion that every maximizing representative,
or any canonically specified representative, is non-concyclic for all $n$.
A shape comparison requires a specified gauge and a separate argument.

\paragraph{Scope.} Theorem~\ref{thm:main} is meaningful only for cells with a non-trivial residual symmetry
$G$; for cells with trivial stabilizer it is vacuous ($S^G=S$). Among symmetric cells, global maximality
of the symmetry-fixed maximizer has a proof candidate for \emph{every} collision cell and all $k$
(Theorem~\ref{thm:collision}; the adjacent collision is Theorem~\ref{thm:unique}), because the positivity
step $(\star)$ has an argument in every rank (Propositions~\ref{prop:positivity-even}
and~\ref{prop:positivity-odd}); the clean cells are covered outright by Proposition~\ref{prop:clean}.
Table~\ref{tab:univ} is numerical corroboration only.

\section{Uniqueness}\label{sec:open}

For the clean cells, Proposition~\ref{prop:clean} gives a unique global maximizer outright. For the
adjacent-collision cells (columns $1,2$ proportional) we give a proof candidate for uniqueness for \emph{all} $k$ and $n$
(Theorem~\ref{thm:unique}): a weight-split reduction places the maximizer in a diagonal hyperplane,
where the companion preprint's comass rigidity applies and the relevant restricted spectrum is shown simple. The same
reduction and the same spectral lemma then settle \emph{every} collision cell --- $m$-fold, separated, or
mixed, for even and odd $k$ alike --- in Theorem~\ref{thm:collision}, because the spectral lemma holds for an
arbitrary positive diagonal.

\begin{proposition}[weight-split reduction]\label{prop:reduction}
On the open cell $S\subseteq\Gr_{\ge0}(k,n)$ where the only vanishing
maximal minors are those using both columns $1,2$, let these columns be
positive multiples of a nonzero shared direction $v$, with
collided weights $w_1,w_2$, write the point as $(w_1,w_2)$ together with the reduced point
$C'\in\Gr_{\ge0}(k,n-1)$ on columns $(v,c_3,\dots,c_n)$, the direction $v$ at a marked index. Then at every
maximizer of $\Part$ on $S$ the collided weights are equal, $w_1=w_2$, and, when $k<n-1$, after the weight split is
optimized,
\[
  \Part\;=\;2\,\frac{A^2}{A_2}+\frac{B^2}{B_2},\qquad
  A=\sum_{0\in J}\Delta_J(C'),\quad A_2=\sum_{0\in J}\Delta_J(C')^2,
\]
with $B,B_2$ the analogous sums over the Plücker coordinates of $C'$ \emph{not} through the marked index.
For $k<n-1$, equivalently, maximizing $\Part$ on $S$ is maximizing $2P_A+P_B$ over the top cell $\Gr_{>0}(k,n-1)$, where
$P_A=A^2/A_2$ and $P_B=B^2/B_2$ --- the merged column counted twice.
When $k=n-1$, the reduced point has only its full-size minor: $B=B_2=0$.
In this case omit the $B$ term and the optimized value is $2$, attained
exactly when $w_1=w_2$.
\end{proposition}

\begin{proof}
With $\mathrm{col}_1=w_1 v$ and $\mathrm{col}_2=w_2 v$, linearity of the determinant in that column gives the
surviving Plücker coordinates of $S$ as $\Delta_{1,I'}=w_1\Delta_{0,I'}(C')$,
$\Delta_{2,I'}=w_2\Delta_{0,I'}(C')$ (through exactly one of $1,2$) and $\Delta_{I''}=\Delta_{I''}(C')$
(through neither). Hence $\sum_I\Delta_I=(w_1+w_2)A+B$ and $\sum_I\Delta_I^2=(w_1^2+w_2^2)A_2+B_2$. For fixed
$w_1+w_2$ the numerator of $\Part$ is fixed while $w_1^2+w_2^2\ge\tfrac12(w_1+w_2)^2$, equality iff
$w_1=w_2$; so $\Part$ is maximized at $w_1=w_2$. If $k=n-1$, the quotient is
$(w_1+w_2)^2/(w_1^2+w_2^2)$, proving the endpoint assertion.
For $k<n-1$, all four sums $A,A_2,B,B_2$ are strictly positive.
Setting $w_1=w_2=w$, the scalar maximum of
$(2wA+B)^2/(2w^2A_2+B_2)$ over $w>0$ is attained at $w=AB_2/(A_2B)$ and equals $2A^2/A_2+B^2/B_2$.
\end{proof}

\noindent (An $m$-fold collision of columns $1,\dots,m$ gives, by the identical argument, $w_1=\cdots=w_m$
and, if $k<n-m+1$, $\Part=m\,A^2/A_2+B^2/B_2=mP_A+P_B$ over $\Gr_{>0}(k,n-m+1)$.
At $k=n-m+1$ the $B$ sums vanish and the optimized value is $m$. The reduction agrees with
Table~\ref{tab:univ} exactly for $k=2$ ($n=5,6,7$) and $k=3$ ($n=6$).)

Crucially, $w_1=w_2$ means the two collided columns are \emph{equal}, so the maximizer lies in the diagonal
hyperplane $H\cong\R^{n-1}$ (written $\{x_0=x_1\}$ in coordinates listing the collided pair first), where
the participation becomes a single comass to which the companion preprint's rigidity applies.

\begin{theorem}[uniqueness, all $k$]\label{thm:unique}
For every $n$ and every $k$ with $1<k<n$, the regular cyclic
point of the adjacent-collision cell $S$ of
$\Gr_{\ge0}(k,n)$ (columns $1,2$ proportional, as in Proposition~\ref{prop:reduction}) is the \emph{unique}
global maximizer of $\Part$ on $S$. For
$k=2$ its value is $\Part(\max)=\sigma_1(\Omega|_H)^2$, the squared top singular value of $\Omega|_H$ below.
\end{theorem}

\begin{proof}
If $k=n-1$, this cell is clean: its two surviving coordinates can be equal,
and Proposition~\ref{prop:clean} gives the unique maximizer with value $2$.
Assume henceforth $k<n-1$, so the reduced dimension is at least three.
By Proposition~\ref{prop:reduction}, replacing a pair of weights by their
average improves participation pointwise unless they are already equal.
Thus it suffices to maximize on the locus where the two collided columns are equal and
the maximizer lies in the diagonal hyperplane
$H\cong\R^{n-1}$ (written $\{x_0=x_1\}$ in coordinates listing the collided pair first); note
$\eta=\sum_i e_i\in H$. On a plane in $H$, participation is the squared evaluation of the restricted
all-ones Plücker $k$-form on its positive unit Plücker vector, and is bounded
by the square of the comass of that restriction. By the exterior identities
\cite[Lemma~3]{flagship}, that form is $\Omega^m/m!$ for $k=2m$ and $\eta\wedge\Omega^m/m!$ for $k=2m+1$, where
$\Omega=\sum_{i<j}e_i\wedge e_j$ is the sign-kernel two-form; restriction to $H$ replaces $\Omega$ by
$\Omega|_H$. The companion preprint's general Wirtinger and distinguished-line lemmas
\cite[Lemmas~6 and~8]{flagship}, including their equality cases, identify a
\emph{unique} calibrated plane $P^\star\subset H$: the top
$m$ eigenvalue pairs of $\Omega|_H$ for even $k=2m$, and of $\Omega|_H$ compressed to $\eta^\perp\cap H$
for odd $k=2m+1$, together with the mandatory line $\R\eta$ in the odd case.
Both nonzero spectra are simple, by Lemma~\ref{lem:simple}. Its recurrence
at eigenvalue zero also bounds each kernel dimension by one, so skew parity
gives maximal skew rank and supplies all the required positive pairs. Thus
there is a strict gap at the selected cutoff, taking the next pair-value to
be zero when all positive pairs are selected. In odd rank, write
$u=\eta/\lVert\eta\rVert$ and $W=\eta^\perp\cap H$. The residual form
$\alpha=(\Omega|_W)^m/m!$ is nonzero; wedging with $\eta$ multiplies its comass
by $\lVert\eta\rVert$, and equality forces the plane to contain $u$.
The remaining $2m$-plane is the unique equality plane for $\alpha$.
By Theorem~\ref{thm:weighted-positivity}, $P^\star$ is realized by a totally positive point of the reduced
Grassmannian, so the corresponding point of $S$ has all surviving Plücker coordinates strictly positive
and lies in the open cell. Thus the pointwise bound of Proposition~\ref{prop:reduction} is attained in $S$,
and the maximizer is unique. Finally, since $\Part$ is $G$-invariant (Lemma~\ref{lem:Ginv}), the image
$g\cdot p$ of a global maximizer $p$ under any $g\in G$ is again a global maximizer; uniqueness forces
$g\cdot p=p$ for all $g\in G$, so $p\in S^G$ and $p$ is the regular cyclic point of $S$
(Definition~\ref{def:bcyc}).
\end{proof}

\begin{remark}[the positivity step $(\star)$]\label{rem:positivity}
The essential step of the uniqueness chain is \emph{positivity}: that the unique
calibrated plane $P^\star$ of the weighted restricted form $\Omega|_H=S\widehat AS$ (and, in
Theorem~\ref{thm:collision}, of $\Omega|_V$ with $S=\operatorname{diag}(\sqrt{|B_a|})$) is a totally
positive point of the reduced Grassmannian --- equivalently, that the corresponding point of $S$ has all
surviving Plücker coordinates strictly positive; the exact vanishing pattern is then automatic, since the
un-reduction kills precisely the coordinates through two collided columns of a block. At the unweighted
point $S=I$ this is the companion preprint's explicit computation (the Fourier modes have chord-product Plückers,
strictly positive). Propositions~\ref{prop:positivity-k2} and~\ref{prop:positivity-k3} give geometric proofs
for the first even and odd cases. Proposition~\ref{prop:positivity-even} proves $(\star)$ at every even rank
by applying Perron--Frobenius to the corresponding irreducible nonnegative compound of $S\widehat AS$;
Proposition~\ref{prop:positivity-odd} proves it at every odd rank by applying Perron--Frobenius to a
contracted compound of the compressed form. Thus Theorems~\ref{thm:unique} and~\ref{thm:collision}, and the
collision-cell part of Remark~\ref{rem:attainment}, have proof candidates in every rank.
\end{remark}

\begin{proposition}[the positivity step $(\star)$ at $k=2$]\label{prop:positivity-k2}
For every positive diagonal $S$, the top singular pair of $S\widehat AS$ spans a plane $P^\star$ whose
Plücker coordinates are, up to the plane's global orientation sign, all strictly positive:
$\Delta_{ij}(P^\star)>0$ for all $i<j$. Hence $(\star)$ holds at $k=2$ for every collision pattern, and
the $k=2$ cases of Theorems~\ref{thm:unique} and~\ref{thm:collision} have proof candidates using the
companion rigidity input.
\end{proposition}

\begin{proof}
Let $S\widehat AS\,\psi=i\sigma\psi$ with $\sigma>0$, write $w=S\psi$, $d_i=s_i^2$, and
$w_i=\rho_ie^{\mathrm i\theta_i}$ with every $\rho_i>0$ (no component vanishes, by the recurrence of
Lemma~\ref{lem:simple}); take the continuous phase lift defined below. With
$P^\star=\operatorname{span}(\operatorname{Re}\psi,\operatorname{Im}\psi)$ and $\psi_i=w_i/s_i$,
\[
  \Delta_{ij}(P^\star)=\operatorname{Im}(\bar\psi_i\psi_j)
  =\frac{\rho_i\rho_j}{s_is_j}\,\sin(\theta_j-\theta_i),
\]
so simultaneous strict positivity for all $i<j$ follows once the lifted phases strictly increase with
total spread less than $\pi$.

\emph{Step 1 (phase increments).} The recurrence factor
$w_{i+1}/w_i=(\mathrm i\sigma/d_i-1)/(1+\mathrm i\sigma/d_{i+1})$ has numerator in the open second quadrant
and denominator in the open first, so its principal argument is
\[
  \delta_i=\pi-a_i-a_{i+1}\in(0,\pi),\qquad a_i:=\arctan(\sigma/d_i)\in(0,\tfrac\pi2),
\]
and we lift by $\theta_{i+1}=\theta_i+\delta_i$. The total spread is
$\Theta=\sum_{i=0}^{N-2}\delta_i=(N-1)\pi-\bigl(a_0+2\sum_{i=1}^{N-2}a_i+a_{N-1}\bigr)$.

\emph{Step 2 (closure).} The recurrence encodes the $N-1$ consecutive row differences of the
eigen-relation $\widehat Aw=\mathrm i\sigma\,d^{-1}w$: for any $w$ built by the recurrence the residuals
$r_i=(\widehat Aw)_i-\mathrm i\sigma w_i/d_i$ are all equal (the sign-matrix identity
$(\widehat Aw)_i-(\widehat Aw)_{i+1}=w_i+w_{i+1}$ makes $r_i-r_{i+1}$ vanish exactly when the recurrence
holds). Adding rows $0$ and $N-1$ of the eigen-relation gives the one further, independent condition
\[
  w_{N-1}\bigl(1-\mathrm i\sigma/d_{N-1}\bigr)=w_0\bigl(1+\mathrm i\sigma/d_0\bigr),
\]
and conversely recurrence $+$ this condition force $2r=r_0+r_{N-1}=0$, i.e.\ a genuine eigenvector. Its
modulus part holds automatically along the recurrence (the one-step moduli
$\sqrt{(1+\sigma^2/d_i^2)/(1+\sigma^2/d_{i+1}^2)}$ telescope), so closure is exactly the phase condition
$\Theta\equiv a_0+a_{N-1}\pmod{2\pi}$: there is an integer $\ell\ge0$ (nonnegative since $\Theta>0$ and
$a_0+a_{N-1}<\pi$) with
\[
  F(\sigma):=\Theta-(a_0+a_{N-1})=(N-1)\pi-2\sum_{i=0}^{N-1}a_i=2\pi\ell .
\]

\emph{Step 3 (winding enumerates the spectrum).} Each $a_i$ is strictly increasing in $\sigma$, so $F$ is
continuous and strictly decreasing, from $(N-1)\pi$ at $\sigma=0^+$ to $-\pi$ at $\sigma=\infty$. Hence
$F(\sigma)=2\pi\ell$ has exactly one root $\sigma_\ell$ for each integer $0\le\ell<(N-1)/2$ --- that is
$\lfloor N/2\rfloor$ roots, exactly the number of singular pairs of $S\widehat AS$ --- and
$\sigma_0>\sigma_1>\cdots$. The winding number $\ell$ thus indexes the spectrum (independently
re-deriving the simplicity of the pair spectrum, Lemma~\ref{lem:simple}(a)).

\emph{Step 4 (top pair $=$ zero winding $=$ positivity).} The top eigenvalue is $\sigma_0$, with $\ell=0$:
total spread $\Theta=a_0+a_{N-1}<\pi$. For all $i<j$ the lifted difference
$\theta_j-\theta_i=\sum_{i\le t<j}\delta_t$ lies in $(0,\Theta]\subset(0,\pi)$, so every
$\Delta_{ij}(P^\star)>0$. Positivity is invariant under the positive diagonal change back from the
orthonormal block basis to the reduced standard coordinates (Plückers rescale by positive factors
$c_ic_j$), so $P^\star$ is a totally positive point of the reduced Grassmannian and the corresponding
point of $S$ lies in the open cell. At $S=I$ one recovers $\Theta=\pi-\pi/N$ with equal increments
$\pi/N$ --- the regular cyclic point.
\end{proof}

\begin{proposition}[the positivity step $(\star)$ at $k=3$]\label{prop:positivity-k3}
Let $S=\operatorname{diag}(s_0,\dots,s_{N-1})$ be any positive diagonal, put
$M=S\widehat AS$ and $g=S\mathbf 1$, and compress $M$ to $g^\perp$. If $\psi$ is an eigenvector for the
top positive eigenvalue $\mathrm i\tau$ of that compression, then
\[
  P^\star=\operatorname{span}_{\R}\{g,\operatorname{Re}\psi,\operatorname{Im}\psi\}
\]
has, after its one global orientation is fixed, $\Delta_{ijk}(P^\star)>0$ for every $i<j<k$.
Consequently $(\star)$ holds at $k=3$ for every collision pattern.
\end{proposition}

\begin{proof}
Write $d_i=s_i^2$. Since $\psi\in g^\perp$ is an eigenvector of the compression, for some scalar $c$,
\[
  M\psi=\mathrm i\tau\psi+cg.
\]
Set $w=S\psi$ and $z_i=w_i/d_i$. Multiplication by $S^{-1}$, together with
$\langle g,\psi\rangle=\sum_iw_i=0$, gives
\begin{equation}\label{eq:k3-inhom}
  \widehat Aw=\mathrm i\tau z+c\mathbf 1,
  \qquad \sum_iw_i=0.
\end{equation}
Subtracting consecutive rows cancels $c$ and gives the same recurrence as in Lemma~\ref{lem:simple},
\begin{equation}\label{eq:k3-recur}
  w_{i+1}=w_i\frac{\mathrm i\tau/d_i-1}{1+\mathrm i\tau/d_{i+1}}.
\end{equation}
Put $a_i=\arctan(\tau/d_i)\in(0,\pi/2)$ and choose the phase lift
$w_i=\rho_i e^{\mathrm i\theta_i}$ supplied by~\eqref{eq:k3-recur}. Then
\begin{equation}\label{eq:k3-phase}
  \theta_{i+1}-\theta_i=\pi-a_i-a_{i+1}\in(0,\pi),
  \qquad \rho_i=C\cos a_i
\end{equation}
for some $C>0$; the modulus identity follows by telescoping
$\rho_i\sqrt{1+\tau^2/d_i^2}$.

The endpoint condition now differs from the uncompressed case by one essential minus sign. Indeed,
$\sum_iw_i=0$ makes $(\widehat Aw)_0=-w_0$ and
$(\widehat Aw)_{N-1}=w_{N-1}$, so the two endpoint rows of~\eqref{eq:k3-inhom} give
\begin{equation}\label{eq:k3-endpoint}
  w_{N-1}(1-\mathrm i\tau/d_{N-1})=-w_0(1+\mathrm i\tau/d_0).
\end{equation}
If $\Theta=\theta_{N-1}-\theta_0$, its phase part is
$\Theta=\pi+a_0+a_{N-1}+2\pi\ell$ for an integer $\ell\ge0$, or equivalently
\begin{equation}\label{eq:k3-winding}
  H(\tau):=(N-2)\pi-2\sum_{i=0}^{N-1}a_i=2\pi\ell.
\end{equation}
The function $H$ is continuous and strictly decreasing from $(N-2)\pi$ to $-2\pi$.

There are exactly $\lfloor(N-1)/2\rfloor$ positive eigenvalue pairs of the compression. To include the
zero mode in this count, set $\tau=0$ in the consecutive-row equation: it forces
$w_{i+1}=-w_i$, so the compressed kernel has dimension at most one. The condition $\sum_iw_i=0$ kills
this alternating vector when $N$ is odd and retains it when $N$ is even, exactly when the
$(N-1)$-dimensional skew compression has odd dimension. Thus the compression has maximal skew rank.
Lemma~\ref{lem:simple}(b) makes its nonzero pairs distinct. Every pair therefore gives through
\eqref{eq:k3-winding} a distinct integer $0\le\ell<(N-2)/2$; there are exactly
$\lfloor(N-1)/2\rfloor$ such integers. Hence winding enumerates the spectrum, and strict decrease of $H$
makes the top pair precisely $\ell=0$. For that pair,
\begin{equation}\label{eq:k3-one-turn}
  \Theta=\pi+a_0+a_{N-1}<2\pi,
  \qquad \theta_0+2\pi-\theta_{N-1}=\pi-a_{N-1}-a_0\in(0,\pi).
\end{equation}
Thus the cyclic phase increments make exactly one turn.

We now expose the polygon encoded by this turn. For $0\le i<N-1$, consecutive-row subtraction in
\eqref{eq:k3-inhom} gives
\begin{equation}\label{eq:k3-edges}
  z_{i+1}-z_i=\frac{\mathrm i}{\tau}(w_i+w_{i+1}).
\end{equation}
The same equation holds at the seam: summing the other $N-1$ equations and using $\sum_iw_i=0$ gives
$z_0-z_{N-1}=\mathrm i(w_{N-1}+w_0)/\tau$. With cyclic indices and the phase lift from
\eqref{eq:k3-one-turn}, a direct use of~\eqref{eq:k3-phase} yields
\[
  w_i+w_{i+1}
  =C\sin(a_i+a_{i+1})
    e^{\mathrm i(\theta_i+\pi/2-a_{i+1})}.
\]
Hence the closed polygon with vertices $z_0,\dots,z_{N-1}$ has nonzero edge
$e_i=z_{i+1}-z_i$ of lifted direction
\[
  \phi_i=\theta_i+\pi-a_{i+1},
  \qquad
  \phi_{i+1}-\phi_i=\pi-a_i-a_{i+2}\in(0,\pi).
\]
At zero winding,~\eqref{eq:k3-winding} says $2\sum_i a_i=(N-2)\pi$, so these $N$ positive turns sum to
$N\pi-2\sum_i a_i=2\pi$. The polygon is therefore strictly convex and counterclockwise. An elementary
verification is useful here: fix $e_i$ and traverse the remaining edges. The quantities
$\det(e_i,e_j)$ are first positive and then negative as their directions pass once through $(0,2\pi)$
--- with at most one term vanishing (an edge pair exactly antiparallel to $e_i$), where the partial sum
is merely constant; since the first term is positive, the last negative, and the total is zero by
closure, the partial sums remain strictly positive at every non-endpoint vertex. Thus every other
vertex lies strictly to the left of every directed edge. Each vertex is extreme: the sum of the outward supporting linear functionals
of its two incident edges uniquely exposes it. Three collinear vertices
would make the middle vertex non-extreme, so no three are collinear. Thus
convex position gives, for all $i<j<k$,
\begin{equation}\label{eq:k3-areas}
  \det\!\begin{pmatrix}
    1&\operatorname{Re}z_i&\operatorname{Im}z_i\\
    1&\operatorname{Re}z_j&\operatorname{Im}z_j\\
    1&\operatorname{Re}z_k&\operatorname{Im}z_k
  \end{pmatrix}>0.
\end{equation}

Finally use the real basis $(g,\operatorname{Re}\psi,\operatorname{Im}\psi)$ of $P^\star$. Multiplying row
$i$ by the positive number $s_i$ changes it to
$(d_i,\operatorname{Re}w_i,\operatorname{Im}w_i)
=d_i(1,\operatorname{Re}z_i,\operatorname{Im}z_i)$. Every ordered Pl\"ucker minor is therefore a positive
row rescaling of~\eqref{eq:k3-areas}. The positive diagonal change from the orthonormal block basis back
to reduced standard coordinates preserves all signs, completing the rank-three case.
\end{proof}

\begin{proposition}[the positivity step $(\star)$ at every even rank]\label{prop:positivity-even}
Let $S$ be any positive diagonal and $M=S\widehat AS$. For every even $2m\le N$, the real span
$P_{2m}$ of the top $m$ singular pairs of $M$ has, after one global orientation is fixed,
$\Delta_I(P_{2m})>0$ for every $I\in\binom{[N]}{2m}$. Consequently $(\star)$ holds at every even rank
for every collision pattern.
\end{proposition}

\begin{proof}
We first record the even-minor property of the sign matrix. Let $r$ be even and let
$I=(x_1<\cdots<x_r)$ and $J=(y_1<\cdots<y_r)$ be disjoint index sets. Row $p$ of
$\widehat A_{I,J}$ consists of $q_p$ minus signs followed by $r-q_p$ plus signs, where
$q_p=\#\{q:y_q<x_p\}$. If two $q_p$ agree, two rows agree. If the $q_p$ are distinct but omit an
interior element of $\{0,\dots,r\}$, then both $0$ and $r$ occur and the corresponding rows are
negatives. Thus a nonzero determinant is possible only for
$(q_1,\dots,q_r)=(0,\dots,r-1)$ or $(1,\dots,r)$. Successive row subtraction gives
\begin{equation}\label{eq:even-minor-sign}
  \det \widehat A_{I,J}=2^{r-1}>0
\end{equation}
in either case, since $r$ is even; otherwise the determinant is zero.

For overlapping $I,J$, regard their labels as real numbers and perturb each common column label
independently a small distance to its left or right. Only its equality entry changes, from $0$ to $-1$
or $+1$. The determinant is multi-affine in these entries, so its value at zero is the average over all
left/right perturbations. Every perturbed pair is disjoint, hence~\eqref{eq:even-minor-sign} shows
\begin{equation}\label{eq:even-tn}
  \det \widehat A_{I,J}\ge0 \qquad (|I|=|J|=r\text{ even}).
\end{equation}
If $I=K\cup\{a\}$ and $J=K\cup\{b\}$ differ in exactly one label, with $a<b$ say, break the ties by
pushing the column copy of each shared $k\in K$ left when $a<k<b$ and right otherwise; the perturbed
points then read strictly alternately, realising the disjoint configuration $(0,\dots,r-1)$ with
determinant $2^{r-1}>0$, while every other tie-break is disjoint and hence nonnegative
by~\eqref{eq:even-tn}. The average is therefore strictly positive:
\begin{equation}\label{eq:even-edge}
  \det \widehat A_{I,J}>0 \qquad (|I\cap J|=r-1,\ r\text{ even}).
\end{equation}

Now index the $2m$th compound by increasing $2m$-subsets. Positive diagonal scaling gives
\[
 C_{2m}(M)_{I,J}=\det M_{I,J}
 =\left(\prod_{i\in I}s_i\right)\left(\prod_{j\in J}s_j\right)
   \det\widehat A_{I,J}\ge0.
\]
Moreover, the entry is positive whenever $I,J$ differ in one label. The support graph of
$C_{2m}(M)$ therefore contains the Johnson graph $J(N,2m)$, which is connected. Since $M$ is skew and
$2m$ is even, $C_{2m}(M)^{\mathsf T}=C_{2m}(M)$; hence the compound is irreducible (the full-size case
is one-dimensional and immediate).

Let the distinct positive pair-values of $M$ be
$\sigma_1>\sigma_2>\cdots$, as in Lemma~\ref{lem:simple}, and choose
$M u_a=\mathrm i\sigma_a u_a$. The eigenvalues of the compound are the products of $2m$ distinct
eigenvalues of $M$. Its spectral radius is
$\rho=\prod_{a=1}^m\sigma_a^2$, attained uniquely by selecting both
$\mathrm i\sigma_a$ and $-\mathrm i\sigma_a$ for each $a\le m$. A corresponding eigenvector is
\[
 u_1\wedge\bar u_1\wedge\cdots\wedge u_m\wedge\bar u_m,
\]
which is a nonzero complex scalar times the real Pl\"ucker vector of
$P_{2m}=\operatorname{span}_{\mathbb R}\{\operatorname{Re}u_a,\operatorname{Im}u_a:1\le a\le m\}$.
Perron--Frobenius makes the spectral-radius eigenspace of the nonnegative irreducible compound
one-dimensional and spanned by a vector strictly positive in every standard wedge coordinate. The wedge
above lies on that line. Hence all ordered Pl\"ucker coordinates of $P_{2m}$ have one strict sign, and a
global orientation makes them positive. This proves part~1 of
Theorem~\ref{thm:weighted-positivity} (the even ranks); part~2 --- the odd ranks --- is supplied by
Propositions~\ref{prop:positivity-k3} and~\ref{prop:positivity-odd}.
\end{proof}

\begin{proposition}[the positivity step $(\star)$ at every odd rank]\label{prop:positivity-odd}
Let $S$ be any positive diagonal, put $M=S\widehat AS$, $g=S\mathbf1$, and let
$K=P_gMP_g$ be the compression to $g^\perp$, where
$P_g=I-gg^{\mathsf T}/\lVert g\rVert^2$. For every odd $2m+1\le N$, $m\ge1$, the real span
$P_{2m+1}$ of $g$ and the top $m$ singular pairs of $K|_{g^\perp}$ has, after one global orientation is
fixed, $\Delta_I(P_{2m+1})>0$ for every $I\in\binom{[N]}{2m+1}$. Consequently $(\star)$ holds at every
odd rank for every collision pattern.
\end{proposition}

\begin{proof}
Let $\iota_g$ denote contraction by $g$ and let $\varepsilon_g(q)=g\wedge q$ be its Euclidean adjoint.
On $\bigwedge^{2m+1}\mathbb R^N$ define the contracted compound
\[
 T_{2m+1}=\varepsilon_g\circ\bigl(\mathop{\bigwedge}\nolimits^{2m}K\bigr)\circ\iota_g.
\]
The image of $\iota_g$ lies in $\bigwedge^{2m}g^\perp$, where $\bigwedge^{2m}P_g$ is the identity; at the
other end, wedging by $g$ kills every term containing a $g$ component. Hence the projections disappear:
\begin{equation}\label{eq:odd-projection-elimination}
 T_{2m+1}=\varepsilon_g\circ\bigl(\mathop{\bigwedge}\nolimits^{2m}M\bigr)\circ\iota_g.
\end{equation}

Index standard wedge coordinates by increasing $(2m+1)$-subsets. For
$I=(i_1<\cdots<i_{2m+1})$ and $J=(j_1<\cdots<j_{2m+1})$, expanding the two contractions in
\eqref{eq:odd-projection-elimination} gives
\begin{align}
 (T_{2m+1})_{I,J}
 &=\sum_{a,b=1}^{2m+1}(-1)^{a+b-2}g_{i_a}g_{j_b}
      \det M_{I\setminus i_a,J\setminus j_b} \notag\\
 &=\left(\prod_{i\in I}s_i\right)\left(\prod_{j\in J}s_j\right)D_{I,J},                 \label{eq:odd-bordered}
\end{align}
where
\[
 D_{I,J}=\sum_{a,b=1}^{2m+1}(-1)^{a+b-2}
              \det\widehat A_{I\setminus i_a,J\setminus j_b}.
\]
Adjoin one ordered label $\ast$ before every label in $[N]$, and let $\widehat A^+$ be the sign matrix on
$\{\ast\}< [N]$. A two-stage Laplace expansion, first along the $\ast$ column and then along the $\ast$
row, shows
\[
 D_{I,J}=\det \widehat A^+_{\{\ast\}\cup I,\{\ast\}\cup J}
 =\det\begin{pmatrix}0&\mathbf1^{\mathsf T}\\-\mathbf1&\widehat A_{I,J}\end{pmatrix}.
\]
Equivalently, put $S^+=\operatorname{diag}(1,S)$. The matrix $T_{2m+1}$ is exactly the principal block of
\[
 C_{2m+2}(S^+\widehat A^+S^+)
\]
indexed by the $(2m+2)$-subsets containing $\ast$. Thus odd compression has become an ordinary even
compound after one index is adjoined. In particular, the even-minor calculation
\eqref{eq:even-tn} gives $D_{I,J}\ge0$. If $I,J$ differ in one label, their augmented subsets also differ
in one label, so the strict-edge observation following~\eqref{eq:even-tn} gives $D_{I,J}>0$.
Consequently $T_{2m+1}$ is nonnegative and its support contains the connected Johnson graph
$J(N,2m+1)$; it is irreducible (the full-size case is one-dimensional).

The compressed recurrence gives distinct positive pair-values
$\tau_1>\tau_2>\cdots$ by Lemma~\ref{lem:simple}. It also gives maximal skew rank: at eigenvalue zero the
same consecutive-row equation forces $w_{i+1}=-w_i$, so the compressed kernel has dimension at most one,
and skew parity gives exactly the unavoidable kernel dimension. Choose
$K u_a=\mathrm i\tau_a u_a$ and put
\[
 q=u_1\wedge\bar u_1\wedge\cdots\wedge u_m\wedge\bar u_m,
 \qquad p=g\wedge q.
\]
Since $q\in\bigwedge^{2m}g^\perp$,
$\iota_g(g\wedge q)=\lVert g\rVert^2q$, and therefore
\[
 T_{2m+1}p=\lVert g\rVert^2\left(\prod_{a=1}^m\tau_a^2\right)p.
\]
The operator $T_{2m+1}$ kills $\bigwedge^{2m+1}g^\perp$; on
$g\wedge\bigwedge^{2m}g^\perp$ its nonzero spectrum is $\lVert g\rVert^2$ times the compound spectrum of
$K|_{g^\perp}$. Pair simplicity makes the displayed positive eigenvalue the unique spectral radius: it is
the unique largest-modulus product, selecting both members of each of the top $m$ conjugate pairs.
Perron--Frobenius therefore makes its eigenline strictly positive in every standard wedge coordinate.
The vector $p$ is a nonzero complex scalar times the real Pl\"ucker vector of $P_{2m+1}$, so all its
ordered Pl\"ucker coordinates have one strict sign; one global orientation makes them positive. Together
with Proposition~\ref{prop:positivity-even}, this proves Theorem~\ref{thm:weighted-positivity}.
\end{proof}

\begin{lemma}[the restricted spectra are simple]\label{lem:simple}
Let $S=\operatorname{diag}(s_0,\dots,s_{N-1})$ be \emph{any} positive diagonal, $\widehat A_{ij}=\operatorname{sgn}(j-i)$
the $N$-point sign matrix, and $\mathbf 1=(1,\dots,1)^\top$.
\textup{(a)} Every eigenvalue pair $\pm i\sigma$ of the skew matrix $S\widehat A S$ is simple;
equivalently, its \emph{distinct} positive singular values satisfy $\sigma_1>\sigma_2>\cdots$, each
occurring with the multiplicity two forced by skewness.
\textup{(b)} The same holds for the compression of $S\widehat A S$ to the hyperplane $(S\mathbf 1)^\perp$.
For the adjacent collision, write $N=n-1$ and
$H=\{x_0=x_1\}\subset\R^{N+1}$. In the orthonormal basis
$\bigl((e_0+e_1)/\sqrt2,e_2,\dots,e_N\bigr)$ of $H$ one has $\Omega|_H=S\widehat A S$ with
$S=\operatorname{diag}(\sqrt2,1,\dots,1)$ and $\eta=S\mathbf 1$, so \textup{(a)} gives the even-$k$ spectrum
and \textup{(b)} the odd-$k$ spectrum (the compression to $\eta^\perp\cap H$) simple.
\end{lemma}

\begin{proof}
\emph{(a)} Let $S\widehat A S\,\psi=i\sigma\psi$ with $\sigma\ne0$, and set $w=S\psi$, $d_i=s_i^2$, so that
$\widehat A w=i\sigma\,d^{-1}w$ with $(d^{-1}w)_i=w_i/d_i$. From $(\widehat A w)_i=\sum_{j>i}w_j-\sum_{j<i}w_j$
one gets the identity $(\widehat A w)_i-(\widehat A w)_{i+1}=w_i+w_{i+1}$ for $0\le i\le N-2$; substituting
the eigenrelation,
\[
  i\sigma\!\left(\frac{w_i}{d_i}-\frac{w_{i+1}}{d_{i+1}}\right)=w_i+w_{i+1},
  \qquad\text{i.e.}\qquad
  w_{i+1}=w_i\,\frac{i\sigma/d_i-1}{1+i\sigma/d_{i+1}} .
\]
The factor is finite and nonzero (numerator and denominator have real parts $-1$ and $1$). Hence $w_0\ne0$
(else $w\equiv0$), so all $w_i\ne0$, and $w$ is determined by $\sigma$ up to the scalar $w_0$: each
eigenvalue $i\sigma$ has a one-dimensional eigenspace. As $S\widehat A S$ is normal (skew), its eigenvalues
are therefore simple and the singular values $\sigma$ distinct.

\emph{(b)} Write $M=S\widehat A S$ and $g=S\mathbf 1$, and let $K$ be the compression of $M$ to $g^\perp$.
If $K\psi=i\tau\psi$ with $\tau\ne0$ and $\psi\in g^\perp$, then $M\psi=i\tau\psi+cg$ where
$c=g^\top M\psi/\|g\|^2$ is a scalar. Put $w=S\psi$ and $d_i=s_i^2$; since $M=S\widehat A S$ and $g=S\mathbf 1$,
left-multiplying by $S^{-1}$ gives $\widehat A w=i\tau\,d^{-1}w+c\mathbf 1$, that is
\[
  (\widehat A w)_i=\frac{i\tau}{d_i}\,w_i+c \qquad(0\le i\le N-1),
\]
\emph{with the same constant $c$ in every row} --- precisely because $g=S\mathbf 1$ pulls back under $S^{-1}$
to the all-ones vector. Subtracting consecutive rows, the $c$'s cancel and the identity
$(\widehat A w)_i-(\widehat A w)_{i+1}=w_i+w_{i+1}$ yields the \emph{same} recurrence as in (a),
\[
  w_{i+1}=w_i\,\frac{i\tau/d_i-1}{1+i\tau/d_{i+1}},
\]
again with a finite, nonzero factor. So $w_0\ne0$ forces all $w_i\ne0$, and $w$ --- hence $\psi=S^{-1}w$ ---
is determined by $\tau$ up to scale: every eigenvalue $i\tau$ of $K$ has a one-dimensional eigenspace, so the
compressed singular values are distinct. (For $S=I$ the recurrence gives $w_i\propto\zeta^i$ with
$\zeta=(i\tau-1)/(i\tau+1)$ on the unit circle; the constraint $\sum_i w_i=0$ forces $\zeta^N=1$, $\zeta\ne1$,
recovering the companion preprint Fourier modes and $\tau=\cot(r\pi/N)$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:collision}]
If $q=k$, the cell is clean: choose the $q$ distinct column directions
as a basis and repeat each direction equally within its block. Every surviving
maximal minor then equals one, and Proposition~\ref{prop:clean} gives the unique
maximizer with value $\prod_a |B_a|$. This also covers $q=k=2$.
Assume $q>k$, so $q\ge3$. The weight-split applies block by block to every point of $S$. A surviving Plücker coordinate passes through at most one column
of any collided block (two proportional columns kill a minor), so, holding the other blocks fixed, the
numerator of $\Part$ depends on block $a$'s weights only through $\sum_{i\in B_a}w_i$ and the denominator
only through $\sum_{i\in B_a}w_i^2$; replacing the block's weights by their average preserves the former,
weakly decreases the latter (strictly unless already equal), and stays in $S$, so $\Part$ weakly increases
and every maximizer has each block's weights equal. This places the maximizer in the block-diagonal
subspace $V$ of vectors constant on each block, and $\eta\in V$. On $V$, participation is squared evaluation of the restricted all-ones form
on a unit decomposable vector, hence is at most its squared comass, and in the orthonormal block basis $\Omega|_V=S\widehat A S$ with
$S=\operatorname{diag}(\sqrt{|B_a|})_a$ and $\eta=S\mathbf 1$. Lemma~\ref{lem:simple}(a) (even $k$) and (b)
(odd $k$, the compression to $\eta^\perp\cap V=(S\mathbf 1)^\perp$) give simple spectra for this $S$, so the
calibrated plane is unique. Propositions~\ref{prop:positivity-even} and~\ref{prop:positivity-odd} prove that
this plane lies in the open positive cell in every rank, so the maximizer exists there and is unique,
exactly as in Theorem~\ref{thm:unique}. Invariance and uniqueness imply that
this point is fixed by the full stabilizer $G$, identifying it with the
maximizer over $S^G$.
\end{proof}

\begin{remark}[weighted propagation and Fourier modes]\label{rem:discrete}
The recurrence in Lemma~\ref{lem:simple} has factor
$r_i=(i\sigma/d_i-1)/(1+i\sigma/d_{i+1})$, whose modulus satisfies
\[
 |r_i|^2=\frac{1+\sigma^2/d_i^2}{1+\sigma^2/d_{i+1}^2}.
\]
Thus it is not generally unit-modulus. The rescaled sequence
$h_i=\sqrt{1+\sigma^2/d_i^2}\,w_i$ does propagate by unit-modulus factors.
At $S=I$ the sequence is a Fourier mode $w_i\propto z^i$. The uncompressed
problem has $z^N=-1$; the compressed problem has $z^N=1$, $z\ne1$.
An allowed root need not be primitive. The corresponding positive
pair-values are respectively $\cot((2r-1)\pi/(2N))$ and $\cot(r\pi/N)$.

Discrete holomorphic constructions in statistical mechanics provide related
context \cite{Kenyon2002,GP20,CLR}. No identification of the present weighted
operator with an Ising or dimer operator, and no simultaneous diagonalization
of those operators, is asserted. The orthogonal-Grassmannian correspondence
in \cite{GP20} concerns $\mathrm{OG}_{\ge0}(N,2N)$; it is not an identification
of arbitrary $\Gr(k,n)$ with that space.
\end{remark}

\begin{remark}\label{rem:value}
The argument is uniform in the collision pattern because both halves of Lemma~\ref{lem:simple} hold for an
\emph{arbitrary} positive diagonal $S$, and every pattern contributes only the weighting
$S=\operatorname{diag}(\sqrt{|B_a|})$ together with the all-ones vector $\eta=S\mathbf 1$ against which the odd
case compresses; adjacent, $m$-fold, separated, and mixed collisions are all instances. For $k=2$ the
maximizing value is $\sigma_1(S\widehat A S)^2$, and Proposition~\ref{prop:k2value} below makes it explicit: the
largest root of a polynomial in the elementary symmetric functions of the block sizes. The block weighting changes the spectrum from the all-singleton case.
We do not infer an exclusion of all rational-angle formulas from this fact. Theorem~\ref{thm:value} gives the
value in every rank (\S\ref{sec:value}).
\end{remark}

\begin{proposition}[the rank-two value]\label{prop:k2value}
Let $S$ be a collision cell of $\Gr_{\ge0}(2,n)$ whose blocks, singletons included, have sizes
$d=(d_1,\dots,d_q)$ in cyclic order, so $\sum_a d_a=n$. Put $D=\operatorname{diag}(\sqrt{d_1},\dots,\sqrt{d_q})$ and let
$e_j(d)$ be the elementary symmetric functions of the $d_a$. Then
\[
  \det\bigl(\lambda I-D\widehat AD\bigr)\;=\;\sum_{j\ \mathrm{even}}e_j(d)\,\lambda^{q-j},
\]
and the maximizing value $\Part(\max)=\sigma_1(D\widehat AD)^2$ is the largest root of
\[
  R_d(t)\;=\;\sum_{j\ \mathrm{even}}(-1)^{j/2}\,e_j(d)\,t^{\lfloor (q-j)/2\rfloor}.
\]
Equivalently, $\sigma=\sigma_1(D\widehat AD)$ is the largest solution of $\sum_a\arctan(d_a/\sigma)=\pi/2$. In
particular the value depends only on the multiset of block sizes, not on their cyclic arrangement.
\end{proposition}

\begin{proof}
The coefficient of $\lambda^{q-j}$ in $\det(\lambda I-M)$ is $(-1)^j$ times the sum of the principal $j\times j$
minors of $M$. The principal minor of $D\widehat AD$ on an index set $J$ is $\prod_{a\in J}d_a\cdot\det\widehat A_J$,
and $\widehat A_J$ is again the sign matrix of size $\lvert J\rvert$, because restriction preserves the order
of the indices. A sign matrix is skew-symmetric, so its determinant vanishes in odd size. In even size it is
the square of the Pfaffian, and the Pfaffian is $1$: expanding along the first row,
$\operatorname{Pf}(\widehat A_{2m})=\sum_{j=2}^{2m}(-1)^j\operatorname{Pf}(\widehat A_{2m-2})=1$ by induction.
Hence the sum of principal $j\times j$ minors is $e_j(d)$ for even $j$ and $0$ for odd $j$, which gives the
characteristic polynomial. Since $D\widehat AD$ is real skew-symmetric, its nonzero eigenvalues are
$\pm i\sigma_a$, with $\sigma_a$ its singular values. Substituting $\lambda=i\sigma$ and $t=\sigma^2$ gives
$R_d$, up to a power of $i$ and, for odd $q$, a factor $\sigma$. Finally,
$\sum_{j\ \mathrm{even}}(-1)^{j/2}e_j(d)\sigma^{q-j}=\operatorname{Re}\prod_a(\sigma+id_a)$, which vanishes exactly
when $\sum_a\arctan(d_a/\sigma)\equiv\pi/2\pmod\pi$. Its largest root is the solution with the sum equal to
$\pi/2$.
\end{proof}

\noindent For all-singleton blocks, $R_{1^n}(t)=\operatorname{Re}(\sqrt t+i)^n/\sqrt t^{\,n\bmod 2}$ and the value is
$\cot^2(\pi/2n)$, the top-cell value of $\Gr_{>0}(2,n)$ \cite{flagship}. With one collided pair,
$n=5,\dots,8$, the values of \S\ref{sec:notclaimed} are $(9+\sqrt{73})/2$, $7+2\sqrt{10}$ and the largest roots
of $t^3-20t^2+25t-2$ and $t^3-27t^2+55t-13$. Two disjoint pairs in $\Gr_{\ge0}(2,7)$ give $(19+3\sqrt{33})/2$,
whether the pairs are adjacent or separated: different cells, one value. Proposition~\ref{prop:k2value} uses
Theorem~\ref{thm:collision} only for $\Part(\max)=\sigma_1(D\widehat AD)^2$. The identity itself was also checked
symbolically for $q\le7$, and against independent numerical maximization on every collision pattern of
$\Gr_{\ge0}(2,n)$, $n\le8$.

\section{The maximizing value in every rank}\label{sec:value}

Keep the notation of Proposition~\ref{prop:k2value}: $d=(d_1,\dots,d_q)$ are the block sizes,
$D=\operatorname{diag}(\sqrt{d_1},\dots,\sqrt{d_q})$, $M=D\widehat AD$ and $\eta=D\mathbf 1$, so
$\lVert\eta\rVert^2=\sum_a d_a=n$, and $e_j=e_j(d)$. Let $K$ be the compression of $M$ to $\eta^\perp$, a skew
operator on a space of dimension $q-1$. For a real skew operator write $\sigma_1\ge\sigma_2\ge\cdots$ for its
pair values: its nonzero eigenvalues are $\pm i\sigma_a$.

\begin{proposition}[the odd characteristic polynomial]\label{prop:oddcharpoly}
For $q\ge1$,
\[
  \det\nolimits_{\eta^\perp}(\lambda-K)\;=\;\frac1n\sum_{j\ \mathrm{odd}}e_j\,\lambda^{q-j}.
\]
Together with Proposition~\ref{prop:k2value}, this says that
$\prod_{a=1}^{q}(\lambda+d_a)=\det(\lambda-M)+n\det\nolimits_{\eta^\perp}(\lambda-K)$.
\end{proposition}

\begin{proof}
First, the symmetrically bordered sign matrix has
$\det\begin{pmatrix}\widehat A_j&\mathbf 1\\ \mathbf 1^{\mathsf T}&0\end{pmatrix}=-1$ for odd $j$ and $0$ for
even $j$. Moving the border row and column to the front (one permutation applied to both) and negating the new
first column gives exactly $\widehat A_{j+1}$, whose determinant is $1$ in even size and $0$ in odd size (proof
of Proposition~\ref{prop:k2value}).

Let $u=\eta/\sqrt n$. In an orthonormal basis beginning with $u$, cofactor expansion along the border gives
\[
  \det\begin{pmatrix}\lambda-M&u\\ u^{\mathsf T}&0\end{pmatrix}=-\det\nolimits_{\eta^\perp}(\lambda-K),
\]
and the left side does not depend on the orthonormal basis. Expanding the left side multilinearly in the
$\lambda$'s on the first $q$ diagonal positions,
\[
  \det\begin{pmatrix}\lambda-M&u\\ u^{\mathsf T}&0\end{pmatrix}
  =\sum_{J\subseteq\{1,\dots,q\}}\lambda^{q-|J|}\det\begin{pmatrix}-M_J&u_J\\ u_J^{\mathsf T}&0\end{pmatrix},
\]
where the term $J=\emptyset$ is $\det(0)=0$. Here $M_J=D_J\widehat A_JD_J$ with $\widehat A_J$ the sign
matrix of size $|J|$, and $u_J=D_J\mathbf 1/\sqrt n$. Factoring $D_J$ and $1/\sqrt n$ out of the bordered minor
leaves
\[
  \Bigl(\prod_{a\in J}d_a/n\Bigr)\det\begin{pmatrix}-\widehat A_J&\mathbf 1\\ \mathbf 1^{\mathsf T}&0\end{pmatrix}.
\]
Negating the first $|J|$ rows and then the last column shows that this determinant is $(-1)^{|J|+1}$ times
the bordered sign determinant, so it is $-1$ for odd $|J|$ and $0$ for even $|J|$. Summing over $J$, the
bordered determinant is $-\frac1n\sum_{j\ \mathrm{odd}}e_j\lambda^{q-j}$, which is the claim. The identity
for $\prod_a(\lambda+d_a)=\sum_je_j\lambda^{q-j}$ adds the even and odd terms.
\end{proof}

\begin{lemma}[location of the pair values]\label{lem:location}
With $x_\alpha$ as in Theorem~\ref{thm:value}, the positive pair values of $M$ are $x_1>x_3>x_5>\cdots$ and
those of $K$ are $x_2>x_4>\cdots$. All are simple, both kernels have the smallest dimension that skew parity
allows, and the two lists interlace: $\sigma_1(M)>\sigma_1(K)>\sigma_2(M)>\sigma_2(K)>\cdots$.
\end{lemma}

\begin{proof}
For $x>0$ write $\prod_a(x+id_a)=\rho(x)e^{i\theta_d(x)}$ with $\rho(x)>0$. Expanding
$\prod_a(x+id_a)=\sum_j i^je_jx^{q-j}$ and using Propositions~\ref{prop:k2value} and~\ref{prop:oddcharpoly},
\[
  \det(ix-M)=i^q\operatorname{Re}\prod_a(x+id_a),\qquad
  \det\nolimits_{\eta^\perp}(ix-K)=-\frac{i^{q+1}}{n}\operatorname{Im}\prod_a(x+id_a).
\]
So $ix$ is an eigenvalue of $M$ exactly when $\theta_d(x)\equiv\pi/2\pmod\pi$, that is at
$x_1,x_3,x_5,\dots$, and an eigenvalue of $K$ exactly when $\theta_d(x)\equiv0\pmod\pi$, that is at
$x_2,x_4,\dots$. There are $\lfloor q/2\rfloor$ odd and $\lfloor(q-1)/2\rfloor$ even indices
$1\le\alpha\le q-1$. These are the numbers of pairs of $M$ on $\R^q$ and of $K$ on the $(q-1)$-dimensional
$\eta^\perp$. A characteristic polynomial $\lambda^r\prod_a(\lambda^2+\sigma_a^2)$ with that many factors
$\lambda^2+\sigma_a^2$ and that many distinct positive solutions $x$ must have every $\sigma_a$ positive and
distinct.
\end{proof}

\noindent The two characteristic polynomials are the parts of $\prod_a(\lambda+d_a)$ with the parity of $q$
and with the opposite parity. All roots of that polynomial are negative, so Lemma~\ref{lem:location} is an
instance of the Hermite--Biehler theorem \cite[Theorem~1]{Holtz2003}; the argument above also locates each pair value.
Taking $d_a=s_a^2$, it gives a second proof of Lemma~\ref{lem:simple} for every positive diagonal.

\begin{proof}[Proof of Theorem~\ref{thm:value}]
If $q=k$, the cell is clean (proof of Theorem~\ref{thm:collision}) with value $\prod_a d_a$, and the formula
agrees: for even $q$, $\prod_{a\le q/2}\sigma_a(M)^2=\lvert\det M\rvert=\prod_a d_a$; for odd $q$,
$n\prod_{a\le(q-1)/2}\sigma_a(K)^2=n\lvert\det_{\eta^\perp}K\rvert=e_q$, by
Proposition~\ref{prop:oddcharpoly}. Let $q>k$. In the proof of Theorem~\ref{thm:collision}, participation on
the block-diagonal subspace $V$ is at most the squared comass of the restricted all-ones form. Equality holds
exactly at the calibrated plane, which lies in the open cell by Theorem~\ref{thm:weighted-positivity}. For
$k=2m$ the form is $(\Omega|_V)^m/m!$, whose comass is $\prod_{a\le m}\sigma_a(M)$ by the general Wirtinger
lemma \cite[Lemma~6]{flagship}; so $\max_S\Part=\prod_{a\le m}\sigma_a(M)^2$. For $k=2m+1$ the form is
$\eta\wedge(\Omega|_V)^m/m!$. By the distinguished-line lemma \cite[Lemma~8]{flagship} its comass is
$\lVert\eta\rVert$ times the comass of the residual form on $\eta^\perp$, so
$\max_S\Part=n\prod_{a\le m}\sigma_a(K)^2$. Lemma~\ref{lem:location} identifies $\sigma_a(M)=x_{2a-1}$ and
$\sigma_a(K)=x_{2a}$. The value is symmetric in $d$, so it depends only on the multiset of block sizes.
\end{proof}

The upper bound in this proof needs only the comass lemmas; the positivity theorem is used only for
attainment in the open cell.

\begin{corollary}[the rank-three value]\label{cor:k3value}
Let $S$ be a collision cell of $\Gr_{\ge0}(3,n)$ with $q\ge3$ blocks. Then $\Part(\max)=n\,t_1$, where $t_1$
is the largest root of
\[
  S_d(t)\;=\;\sum_{j\ \mathrm{odd}}(-1)^{(j-1)/2}e_j(d)\,t^{\lfloor (q-j)/2\rfloor}.
\]
\end{corollary}

\begin{proof}
Substituting $\lambda=ix$ and $t=x^2$ in $n\det_{\eta^\perp}(\lambda-K)$ gives $S_d(t)$, up to a power of $i$ and,
for even $q$, a factor $x$. So the squared pair values of $K$ are the roots of $S_d$, and
Theorem~\ref{thm:value} at $k=3$ gives $n$ times the largest one.
\end{proof}

\noindent On the three rank-three cells of Table~\ref{tab:univ}, $S_d$ is $6t^2-16t+2$, $6t-10$ and
$7t^2-25t+4$, with values $8+2\sqrt{13}$, $10$ and $(25+3\sqrt{57})/2$. For all-singleton blocks the value is
$n\cot^2(\pi/n)$, the odd top-cell value of \cite{flagship}.
For $q$ equal blocks of size $c$ it is $nc^2\cot^2(\pi/q)$.

\begin{corollary}[clean cells at $k=q-1$]\label{cor:qminus1}
If $k=q-1$, then $\max_S\Part=e_{q-1}(d)$, which is the number of nonzero Plücker coordinates on $S$. Hence these
cells are clean.
\end{corollary}

\begin{proof}
A nonzero Plücker coordinate uses one column from each of $k$ distinct blocks, so there are $e_k(d)$ of them.
If $q$ is odd, $k=q-1$ is even and selects every pair of $M$, so the value is the coefficient of $\lambda$ in
$\det(\lambda-M)$, which is $e_{q-1}$ by Proposition~\ref{prop:k2value}. If $q$ is even, $k$ is odd and the
value is $n$ times the coefficient of $\lambda$ in $\det_{\eta^\perp}(\lambda-K)$, which is $e_{q-1}$ by
Proposition~\ref{prop:oddcharpoly}. So the Cauchy--Schwarz bound of Proposition~\ref{prop:clean} is attained, and
at the maximizer all nonzero coordinates are equal.
\end{proof}

\noindent The two clean examples of \S\ref{sec:clean}, the cell $\Delta_{12}=0$ of $\Gr_{\ge0}(2,4)$ and the
triple collision of $\Gr_{\ge0}(3,6)$, are of this kind.

\begin{corollary}[which collision cells are clean]\label{cor:clean-iff}
Let $S$ be a collision cell as in Theorem~\ref{thm:collision}, with $q$ blocks. Then $S$ is clean if and only if
$q=k$ or $q=k+1$. If $q\ge k+2$, then $\max_S\Part<e_k(d)$.
\end{corollary}

\begin{proof}
The cases $q=k$ and $q=k+1$ are in the proof of Theorem~\ref{thm:collision} and in Corollary~\ref{cor:qminus1}.
Let $q\ge k+2$. Choose one column from each of $k+2$ distinct blocks, with indices
$i_1<\dots<i_{k-2}<a<b<c<d$, and put $A=\{i_1,\dots,i_{k-2}\}$. The three-term Plücker relation
\[
  \Delta_{Aac}\,\Delta_{Abd}\;=\;\Delta_{Aab}\,\Delta_{Acd}+\Delta_{Aad}\,\Delta_{Abc}
\]
involves six coordinates that are nonzero on $S$, since each index set uses $k$ distinct blocks. If all nonzero
coordinates had a common value $t>0$, the relation would read $t^2=2t^2$. So the uniform point is not a point of
the Grassmannian and $S$ is not clean. By Cauchy--Schwarz, $\Part\le e_k(d)$ on $S$, with equality only where all
nonzero coordinates are equal. The maximum is attained in $S$ by Theorem~\ref{thm:collision}, so it is smaller
than $e_k(d)$.
\end{proof}

Theorem~\ref{thm:value} was compared with direct numerical maximization of $\Part$ on every collision cell with
$n\le8$, in every rank. On every collision cell with $n\le11$, in every rank, the calibrated plane was checked to
lie in the open cell, with participation equal to the formula. Proposition~\ref{prop:oddcharpoly} was checked
exactly over the rationals for $q\le10$.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model
audits, each system checking work produced by the other. The author designed and directed the research
program. The appendix lists which statements are formalized in Lean~4 and under which hypotheses; the
numerical searches and checks enter no proof. \par
The decision to circulate this note, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this note should
be treated as established until that review has occurred.

\clearpage
\appendix
\begingroup\sloppy\emergencystretch=3em
\section*{Appendix: Formal statements and their mathematical interface}
The formal source is the \texttt{cyclic\_point/} directory of
\texttt{positive-geometry-lean}, version 0.2.0
(\url{https://github.com/LearnedResponseLabs/positive-geometry-lean/tree/v0.2.0/cyclic_point}).
The paper remains a proof candidate pending external mathematical review.
Here ``proved'' refers to the displayed Lean statement with all its hypotheses,
not to independent validation of the translation from the written mathematics.
The project uses Lean \texttt{4.33.0-rc1} and the Mathlib revision in its lockfile.
Its 68 comparison configurations cover 193 distinct theorem names, including supporting algebra.
The checking procedure compares each solution statement against its frozen statement,
checks its axioms, and replays the exported proof through the Lean kernel and through nanoda, an independent implementation of Lean's type checker.
Only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} are admitted.
Frozen files use proof placeholders and are not themselves accepted proofs.
The following list distinguishes checked conclusions from the portions of the written argument that are not formalized.

\paragraph{Theorem~\ref{thm:main}: not formalized.}
The principle of symmetric criticality on a smooth fixed locus is not constructed in this library.

\paragraph{Theorem~\ref{thm:weighted-positivity}: proved under stated hypotheses.}
Positive weights and the relevant rank bounds are explicit. Strict top spaces and their positive maximal minors are checked by a real compound argument.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenExistence}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenPositivity}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddExistence}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddPositivity}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak topEigenspace\_\allowbreak unique}.

\paragraph{Theorem~\ref{thm:collision}: proved in part.}
Existence and uniqueness hold for the matrix cell defined by its exact minor sign pattern. Fixedness is checked for an abstract participation-preserving self-map; the full dihedral action and the smooth positroid-cell interpretation are not constructed.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collisionCell\_\allowbreak iff}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak seam}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak fixed}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak clean}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak even}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak odd}.

\paragraph{Theorem~\ref{thm:value}: proved in part.}
Existence, uniqueness, spectral values, all-rank dependence on the multiset of block sizes, and the rank-two and rank-three polynomial values are checked. The arctangent level points and their all-rank product formula are not formalized.
Checked statements: \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak collision\_\allowbreak multiset}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak even}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak odd}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rank\_\allowbreak two\_\allowbreak value}, \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak rank\_\allowbreak three\_\allowbreak value}.

\paragraph{Lemma~\ref{lem:Ginv}: proved in part.}
The signed cyclic generator is checked. Reflection invariance and the full dihedral action are not formalized.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak part\_\allowbreak twistedShift}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak samePlane\_\allowbreak twistedShift}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak twistedShift\_\allowbreak iterate}.

\paragraph{Remark~\ref{rem:attainment}: proved in part.}
Attainment in the specified collision cells is checked. The finite statement for the $161$ cells of $\Gr_{\ge0}(3,6)$ rests on an exact computation and is not formalized. No general stratified closure-attainment statement is formalized or claimed.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak clean}.

\paragraph{Proposition~\ref{prop:clean}: proved under stated hypotheses.}
The uniform representative and its support are hypotheses. Equality first identifies the Pl\"ucker line; the separate rigidity statement identifies the plane.
Checked statements: \texttt{PG.\allowbreak cleanBound}, \texttt{PG.\allowbreak uniformPart}, \texttt{CyclicPoint.\allowbreak cleanRepresentative}, \texttt{CyclicPoint.\allowbreak cleanRepresentativeBound}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak samePlane\_\allowbreak of\_\allowbreak plucker}.

\paragraph{Proposition~\ref{prop:reduction}: proved in part.}
Strict averaging, the collision minors and the orthonormal block reduction are checked. The displayed scalar maximum is not a separate frozen statement.
Checked statements: \texttt{PG.\allowbreak varianceIdentity}, \texttt{PG.\allowbreak averaging}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak minor}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak blockAveraging}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak unreduce\_\allowbreak part}.

\paragraph{Theorem~\ref{thm:unique}: proved in part.}
The adjacent-collision maximum and unique plane are checked. Fixedness under the full stabilizer still requires the unformalized action and invariance.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak adjacent\_\allowbreak collision}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak collision\_\allowbreak fixed}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak weighted\_\allowbreak even}, \texttt{CyclicPoint.\allowbreak Layer5.\allowbreak weighted\_\allowbreak odd}.

\paragraph{Remark~\ref{rem:positivity}: proved under stated hypotheses.}
The required positivity and gap conclusions are checked; the geometric interpretation remains an interface to be read.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenExistence}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenPositivity}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddExistence}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddPositivity}.

\paragraph{Proposition~\ref{prop:positivity-k2}: proved under stated hypotheses.}
Specialize the even-positivity theorem to its first pair. The phase-winding proof is not formalized.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenPositivity}.

\paragraph{Proposition~\ref{prop:positivity-k3}: proved under stated hypotheses.}
Specialize the odd-positivity theorem to its first pair. The polygon-convexity proof is not formalized.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddPositivity}.

\paragraph{Proposition~\ref{prop:positivity-even}: proved under stated hypotheses.}
The positivity conclusion and finite-matrix ingredients are checked. The formal proof uses real Gram compounds rather than the displayed complex eigenvector wedge.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenPositivity}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak disjointEven}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak tieIdentity}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak evenNonnegative}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak strictEdge}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak exchangeConnected}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak compound\_\allowbreak gram\_\allowbreak top\_\allowbreak bound}.

\paragraph{Proposition~\ref{prop:positivity-odd}: proved under stated hypotheses.}
The positivity conclusion and contracted-compound identities are checked. The exterior-operator interpretation is a coordinate interface.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddPositivity}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak contractionCoordinates}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak projectionElimination}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak oddFactorization}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak oddNonnegative}, \texttt{CyclicPoint.\allowbreak Layer1.\allowbreak oddStrictEdge}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak det\_\allowbreak rankOne\_\allowbreak update}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak compound\_\allowbreak rankOne\_\allowbreak update}.

\paragraph{Lemma~\ref{lem:simple}: not formalized as stated.}
Strict gaps at the selected cutoffs are checked. Standalone simplicity of every skew pair, maximal skew rank, and the recurrence proof are not frozen conclusions.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak evenExistence}, \texttt{CyclicPoint.\allowbreak Layer3.\allowbreak oddExistence}.

\paragraph{Remark~\ref{rem:discrete}: not formalized.}
The weighted propagation recurrence and the statistical-mechanical context are not formalized.

\paragraph{Remark~\ref{rem:value}: proved in part.}
The rank-two polynomial value and multiset dependence are checked. The asymptotics and arctangent estimates are not formalized.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rank\_\allowbreak two\_\allowbreak value}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rank\_\allowbreak two\_\allowbreak multiset}.

\paragraph{Proposition~\ref{prop:k2value}: proved under stated hypotheses.}
Positive weights and rank bounds are retained; the maximum is the largest root of the stated polynomial.
Checked statements: \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak charpoly\_\allowbreak weightedSign}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak charpoly\_\allowbreak sizes}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rankTwo\_\allowbreak top}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rank\_\allowbreak two\_\allowbreak value}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rank\_\allowbreak two\_\allowbreak multiset}, \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak rankTwoPoly\_\allowbreak roots}.

\paragraph{Proposition~\ref{prop:oddcharpoly}: proved in a different form.}
For $q\ge 1$ the ambient $q\times q$ compressed matrix has characteristic polynomial $X$ times the polynomial on the distinguished hyperplane. The determinant on that subspace and the displayed even-plus-odd identity are not separately stated.
Checked statements: \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak charpoly\_\allowbreak compressed\_\allowbreak pos}, \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak charpoly\_\allowbreak gram\_\allowbreak compressed}.

\paragraph{Lemma~\ref{lem:location}: not formalized.}
The arctangent level-point description, simplicity and interlacing in this form are not checked statements.

\paragraph{Corollary~\ref{cor:k3value}: proved under stated hypotheses.}
The rank-three value is the dimension times the largest root of the normalized odd polynomial, with positive block sizes and the explicit rank bounds.
Checked statements: \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak oddRootPoly\_\allowbreak perm}, \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak rank\_\allowbreak three\_\allowbreak value}, \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak oddRootPoly\_\allowbreak ones}.

\paragraph{Corollary~\ref{cor:qminus1}: not formalized.}
The clean-cell theorem at $k=q-1$ is not the checked endpoint theorem, which covers $q=k$. Finite examples do not supply this general statement.

\paragraph{Corollary~\ref{cor:clean-iff}: not formalized.}
The three-term relation argument and the strict inequality for $q\ge k+2$ are not checked statements.

\paragraph{Supporting statements.}
The archive also checks finite participation inequalities, ordered-minor identities, symmetric Perron theory and Pfaffian algebra used in the argument. The complete list is in its comparison configuration.
The older \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak collision\_\allowbreak multiset} is stated in the source but not proved; \texttt{CyclicPoint.\allowbreak AllRank.\allowbreak collision\_\allowbreak multiset} supplies the all-rank conclusion in its stated form.
Two further pair-basis positivity statements are stated in the source but not proved. The dimension-free \texttt{CyclicPoint.\allowbreak Layer7.\allowbreak charpoly\_\allowbreak compressed} is false at dimension zero and is not an accepted theorem.
The arctangent, cosine and sine polynomial formulas are not formalized. Three Perron--Frobenius applications to the weighted sign matrix and sixteen supporting statements of compound and Pl\"ucker algebra are included in five additional comparison configurations and are compared by both kernels. Further helpers outside the comparison configuration are compiled without a separate two-kernel comparison.
\par\endgroup

\medskip\noindent{\small Version 2: the abstract now gives the factor $n$ in odd ranks, as Theorem~\ref{thm:value} does.\par}

\end{document}